\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=157mm,textheight=246mm,headheight=14pt,headsep=16pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs,enumitem,array,tabularx}
\usepackage[hyphens]{url}
\definecolor{ink}{HTML}{183B50}
\definecolor{sea}{HTML}{16625D}
\definecolor{CrossRef}{HTML}{B51F38}
\definecolor{CiteLink}{HTML}{1753AE}
\definecolor{PaperLink}{HTML}{00734F}
\usepackage[colorlinks=true,linkcolor=CrossRef,citecolor=CiteLink,urlcolor=PaperLink,filecolor=PaperLink,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\setlist{leftmargin=2em,topsep=3pt,itemsep=2pt}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{6pt plus 2pt minus 2pt}}
\allowdisplaybreaks[2]
\title[Small multiplicities in cyclotomic values]{Small multiplicities in homogeneous\\ cyclotomic values}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\date{Revised version of the \href{https://www.alphaxiv.org/abs/2612.homogeneous-cyclotomic-small-multiplicities}{alphaXiv preprint}, 15 December 2026}
\hypersetup{pdftitle={Small multiplicities in homogeneous cyclotomic values},pdfauthor={Santiago Pineda Montoya},pdfsubject={Implications of Beal's conjecture, III}}
\begin{document}
\begin{abstract}
Let $a,y$ be coprime integers with $0<|y|<a$. For every $n\ge12$ we obtain a prime $\ell\nmid a-y$ occurring exactly once or twice in $(a^n-y^n)/(a-y)$, conditional on the dihedral height comparison and local estimates used in the December 2026 preprint on Beal's conjecture. If the odd part $m$ of $n$ satisfies $\varphi(m)/m>10/11$, the prime can be chosen with $\operatorname{ord}_\ell(a/y)=n$. For large odd parts we obtain a product bound with a weaker
totient condition. Separately, under ordinary rational $abc$,
on every coprime progression of length at least $c\log\log\log x$
in $(x/2,x]$, all but a vanishing proportion of the indices have
almost the full cyclotomic logarithmic mass in primitive primes
of multiplicity one, simultaneously for all bases. Under an explicit
varying-field radical inequality we obtain a relative error
$O_\alpha(1/\log\log n)$ for every large index, prescribing also
the reduction of $\gamma^{n/m}$ at a primitive $m$th root.
The degree $d$ of the algebraic base and $m\mid n$ may grow with
$dm\le n\exp(-(\log n)^\alpha)$ for any fixed $0<\alpha<1$.
\end{abstract}
\maketitle
\markboth{Implications of Beal's conjecture, III}{Small multiplicities in cyclotomic values}
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
A prime can first divide a difference of powers at a prescribed
index and still occur there to high multiplicity. For an obstruction
to a perfect power one needs control of that multiplicity as well as
of the first index. We separate the two requirements and allow the
ratio of the bases to vary over the rationals.

Fix integers $a,y$ with $0<|y|<a$ and $\gcd(a,y)=1$. For each positive integer $n$ put
\[
 N_n=a^n-y^n,\qquad F_n(a,y)=\frac{N_n}{a-y}.
\]
A prime $\ell\mid N_n$ is \emph{primitive at $n$} if it divides no $N_j$ with $1\le j<n$. Since $\ell\nmid ay$, the ratio $a/y$ defines a
unit modulo $\ell$. Writing $\operatorname{ord}_\ell(a/y)$ for its
multiplicative order, primitivity is equivalent to
$\operatorname{ord}_\ell(a/y)=n$. Its \emph{multiplicity} is $v_\ell(N_n)$, with $v_\ell(\ell)=1$. The question is whether a primitive divisor can be required to have multiplicity at most two. Even the weaker demand that $\ell\nmid a-y$ and $1\le v_\ell(N_n)\le2$ would rule out a cube-full homogeneous repunit. A positive integer is called cube-full if each prime dividing it has multiplicity at least three. This includes $1$.

The primitive divisor theorem of Bilu, Hanrot and Voutier~\cite{bhv} gives existence for Lucas and Lehmer numbers at all indices above thirty. Multiplicity poses a separate problem. Assuming rational $abc$, Riasat~\cite[Theorem 1.1]{riasat} obtains multiplicity one for almost every index of a fixed nondegenerate Lucas sequence. The issue here is uniformity as both bases vary, with an explicit starting index and a weaker allowable multiplicity. At prime indices a related perfect-power equation for distinct odd prime exponents is treated in a preprint of Mih\u ailescu~\cite{mih}. A cube-full value may have relatively prime multiplicities.

We use the per-point spectral comparison for the dihedral cover
in the proposed proof of Beal's conjecture~\cite{beal,spectral}.
Beal's conclusion about three perfect powers alone does not supply the
comparison. The guide~\cite{lean} describes a separate Lean proof of
Beal. The analytic estimates used here require independent verification.

\subsection{Main results}
Throughout, $\log$ denotes the natural logarithm, $\varphi$ Euler's totient, and all decimals in inequalities are exact rationals. For $d\ge1$ put $\operatorname{rad}(d)=\prod_{\ell\mid d}\ell$,
the product over its distinct prime divisors. Write $\mathcal D$
for Hypothesis~\ref{hyp:D} in Section~\ref{sec:input}. Both theorems
below depend on the single-point comparison for the dihedral cover
and the accompanying local estimates. We invoke neither Beal's
assertion nor the one-base repunit theorem of~\cite{beal} as a
premise. In particular, specializing the latter to rational bases
would require a new argument.

\begin{theorem}\label{th:main}
Assume $\mathcal D$. Let $a,y$ be as above and let $n\ge12$. There is a prime $\ell$ with
\[
 \ell\nmid a-y,\qquad v_\ell(F_n(a,y))=v_\ell(N_n)\in\{1,2\}.
\]
If $n=2^i m$, where $m$ is odd and $\varphi(m)/m>10/11$, one can require $\operatorname{ord}_\ell(a/y)=n$. Here $\varphi(1)=1$.
\end{theorem}

The stronger assertion includes all indices $2^i p^j$ with $p\ge13$ prime, $j\ge1$ and $i\ge0$. It also includes indices with arbitrarily many distinct prime divisors. For instance, $m=19^j29^k$ with $j,k>0$ has ratio $504/551>10/11$. A quantitative restriction on the product of the small-multiplicity primes is useful even when just one prime would suffice.

\begin{theorem}\label{th:prod}
Assume $\mathcal D$. For a prime $p\ge13$, set
\[
 R_p=\prod_{\substack{\operatorname{ord}_\ell(a/y)=p\\1\le v_\ell(N_p)\le2}}\ell,
 \qquad L_p=\prod_{\substack{\operatorname{ord}_\ell(a/y)=p\\v_\ell(N_p)\ge4}}\ell.
\]
In a product over orders the primes are restricted to $\ell\nmid ay$. Empty products are $1$. Then
\[
 .235\log R_p>D_p\log a+.0364\log L_p-.520,
 \quad
 D_p=p(.146745+.04202-1/6)-.235-\eta_p ,
\]
where $\eta_{13}=.034$ and $\eta_p=.031$ for $p\ge17$.
\end{theorem}

Theorem~\ref{th:wide} gives two lower bounds for the product
at arbitrary orders with odd part at least $47$. In particular
the exact-order conclusion holds at $n=2^i11^j$, $j\ge3$,
without the finite searches. Theorem~\ref{th:short} instead
gives multiplicity \emph{one} on short progressions under a
separate input. Its exceptional indices do not depend on the
bases. Neither of these two theorems uses a finite table.
Theorem~\ref{th:moving} gives a pointwise result under the
separate field hypothesis of Section~\ref{sec:moving}, with
a quantitative prime norm bound in Corollary~\ref{cor:largenorm}.
The extension concerns a growing degree, quantitative error and
a specified local root, beyond the bounded-degree simple mass
estimate in the author's earlier work~\cite{StewartPM}.

\subsection*{Relation to earlier and concurrent work}
For $y=1$ the existence of a prime of multiplicity one or two
at the threshold twelve is already part of~\cite[Theorem~8.1]{beal}.
The homogeneous assertion allows a varying denominator and either
sign. For example, clearing denominators in a rational specialization
does not turn it into a specialization at an integer base.
The fixed-sequence, almost-all-index assertion of~\cite{riasat}
asks for multiplicity one. Our uniform result allows multiplicity
two and requires a different height input. The simple primitive mass estimates of~\cite{StewartPM}
also bear on the second question. Here even the location of a
short progression can vary adversarially with its upper endpoint.
The extra totient condition applies to exact multiplicative order,
whereas the product estimate keeps track of all eligible primes
at a prime index.

\subsection{Proof strategy and dependencies}
The method keeps track of primes of multiplicity one or two in $N_n$ before extracting a cyclotomic factor. At a prime index $p$ the only possible orders are $1$ and $p$. For composite indices the proper factors have to be controlled together. We measure $a^n$ and $N_n$ together. For prime indices above
thirteen this choice suffices. At thirteen, measuring both bases in
a second comparison bounds $|y|/a$ and reduces the problem to two
finite ranges. For odd composite lengths we extract a quotient
indexed by a prime divisor of the length. For an even length $2k$
we use $a^k+y^k$. Finally we bound the product of the proper
cyclotomic factors and lift the order to obtain the totient criterion.
The height bounds in these steps are conditional on $\mathcal D$.
Sections~\ref{sec:short} and~\ref{sec:moving} can instead be read
after Lemma~\ref{phiestimate}. The last section isolates small
prime factors in a cyclotomic extension and uses two truncations
to count exact orders in the remaining range.

\section{The analytic input and admissible orderings}\label{sec:input}
The same identity will be used with two choices for the term
labelled $A$. The spectral comparison requires an irrationality
condition on the points of the cover. We specify that condition
here so it can be checked afresh whenever the ordering changes.

Consider nonzero pairwise coprime integers satisfying $A=B+C$. We call this a primitive sum. Put $M=\max(|A|,|B|,|C|)$ and $H=\log M$. On the dihedral cover of~\cite[(3.1)--(3.2)]{beal}, one has
\[
 r^2=-B/C,\qquad U^3=\frac{1+r}{1-r},\qquad
 P_U=[1-U:\zeta-\zeta^2U],
\]
where $\zeta$ is a primitive cube root of unity. The two choices of $r$ and three choices of $U$ give six marks $P_U$. For a rational prime $q$, take the local valuation $v$ normalized by $v(q)=1$ in the local algebraic closure.

\begin{hypothesis}[$\mathcal D$]\label{hyp:D}
We assume the following inputs from the preprints of 14 December
2026. Only the dihedral profile
$2\mathbf 1_{[1,2)}+\mathbf 1_{[2,5)}$ is used, with total mass
$13/10$ against $dz/z^2$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For a nonrational mark $P$ let $\mathfrak h(P)$ be its
logarithmic height with the metric of~\cite[\S3]{beal}. In a Galois
field $K$ containing the marks, put
$n_v=[K_v:\mathbb Q_q]/[K:\mathbb Q]$ for each place $v\mid q$.
For the finitely supported gains $g_v(P)$ allowed by
\cite[(4.2)]{beal}, after the flag charge, assume
\[
 \sum_q\sum_{v\mid q}n_v g_v(P)\log q
 \ \le\ \mathfrak h(P)+\Phi_D,\qquad \Phi_D<-.256040 .
\]
This is~\cite[(4.3)--(4.4)]{beal}, using
\cite[Theorem~3.3]{spectral} at one mark at a time. Each local test
uses one flag basis and one weight throughout the profile.
\item We use the mean-height identity~\cite[Lemma~3.2]{beal}
and the first-order and local gain rules of
\cite[Lemmas~4.1--4.2, 5.1--5.3, 6.1, 6.3--6.4]{beal},
including the tests (4.9), (5.2) and (6.2) there. We require these
rules for the local contacts in Lemma~\ref{lem:rates} whenever
the marks are nonrational. In particular we assume the pointwise
tests in this scope, even if $|A|$ is not smallest.
\end{enumerate}
\end{hypothesis}

The finite height correction $\delta_v(P_U)$ is zero for $q>3$.
At $q=3$ it equals $\min\{1/2,v(1-U)\}$ when $v(U)\ge0$ and
zero otherwise. At $q=2$ it is
\[
 \delta_v(P_U)=
 \bigl(\min\{v(1-r),v(1+r)\}-\min\{0,v(r)\}\bigr)/3 .
\]
For each prime $q$ choose a real target $\gamma_q$ depending on the
orders of $B,C$ and zero when both are units. With the bar denoting
the arithmetic mean over the six marks, set
$\lambda_v=\gamma_q-\overline{g_v+\delta_v}$.
A bound $\lambda_v\le\lambda_q$ at all $v\mid q$ suffices since
$\sum_{v\mid q}n_v=1$. The inequality used below is
\begin{equation}\label{eq:height}
 \sum_q\gamma_q\log q
 <
 \frac H6+R_D+\frac14\log3-.256040+\sum_q\lambda_q\log q.
\end{equation}
Here
\begin{equation}\label{eq:arch}
 u=\frac{|A|}{M},\quad s=\frac{|B|+|C|}{M},\quad
 R_D=\frac12\log Z,\qquad Z^3=3u^{2/3}Z+2s,\quad Z>0.
\end{equation}

\begin{lemma}\label{lem:arch}
Subject to $\mathcal D$, equation~\eqref{eq:height} applies when $BC<0$, whether or not $|A|$ is smallest. More generally it applies whenever all marks are nonrational. One has $R_D<.347$ in general and $R_D<.313$ when $|A|$ is smallest.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:arch}]
Equation (4.6) in~\cite{beal} is stated for the dihedral cover with $|A|$ smallest. We need its derivation. The ordering is used in Lemma 3.1 there to ensure nonrationality. If $P_U$ were rational, inversion and conjugation of its coordinates would give $U\in\mathbb Q(\zeta)$ and $|U|=1$. For $BC<0$, $r$ is real and nonzero, so $|1+r|\ne|1-r|$. This excludes such a mark. With nonrationality known, the pointwise inequality (4.3) applies separately at all six marks. Their average, with the height identity of Lemma 3.2 and the scalar bound (4.4), gives~\eqref{eq:height} exactly as in (4.6). The height identity follows by multiplying the two factors $1\pm r$ and evaluating their absolute values in (3.4)--(3.6), operations independent of the ordering. Explicitly, the mean height is
$H/6+R_D+(\log3)/4-\sum_q\sum_{v\mid q}n_v\overline{\delta_v}\log q$.
Adding the correction to both sides of the averaged single-mark
comparison and substituting the definition of $\lambda_v$ gives the
claimed sign of the loss term.

For $Z>0$, the function $Z^2-2s/Z$ is strictly increasing
from $-\infty$ to $+\infty$. Thus the positive root in
\eqref{eq:arch} is unique. As $s\le2-u$ and $4+2u-6u^{2/3}\ge0$ for $0<u\le1$, substituting $Z=2$ bounds the root above by $2$. If $|A|$ is smallest, $s=2-u$ and $u\le1/2$. At $Z=1.87$ the quantity $3u^{2/3}Z+4-2u$ increases up to $u=1/2$, where it is less than $1.87^3$ (use $2^{-2/3}<.63$). This proves both bounds.
\end{proof}

\subsection{Local rates used in the two comparisons}
The first ordering measures the contribution of primes of small multiplicity in the
difference. The second controls the smaller base. The distinction
matters at index thirteen, where a bound for the larger base alone
would leave a much larger search.

Set
\[
 h=.04202,\quad r_0=1/6,\quad \sigma=.146745+h-r_0,\quad
 c_*=(1/4+7/78)\log3-.256040<.118.
\]
For integers $k\ge6$ put $b_k=.813+(k-6).146745$ and
$\beta_k=4(.05112)+(k-4)(.107545)/2$. When the sharper large-order estimate is used for $k\ge13$, take instead $\alpha_k=.146745k-\eta_k$ with $\eta_{13}=.034$, $\eta_k=.031$ for $k\ge14$. On the terms $|B|=a^k$ we use either $b_k$ or $\alpha_k$ as indicated.

\begin{lemma}\label{lem:rates}
Assume $\mathcal D$ and nonrationality of all marks. Let $|B|=a^k$, $k\ge6$, and $\xi_k=b_k$ or, when available, $\xi_k=\alpha_k$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose $|A|=b^k$ for an integer $b>0$. Write $E$ for the product of all primes of multiplicity one or two in $|C|$. Let $L$ be a square-free product of primes $q>3$ with $v_q(C)\ge4$. Then
\begin{equation}\label{eq:first}
 \xi_k\log a+h\log |C|+.0364\log L
 < r_0H+R_D-.043+.235\log E .
\end{equation}
For any $q>3$ with $v_q(C)=2$, one may deduct $.15096\log q$ from the right.
\item Suppose $|C|=b^k$. Write $E$ for the product of all primes of multiplicity one or two in $|A|$. Then
\begin{equation}\label{eq:second}
 \xi_k\log a+\beta_k\log b
 < r_0H+R_D+.118+\tfrac{10}{39}\log E-\tfrac3{13}\log2.
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:rates}]
In the local tests, a flag specifies a rational line in the chart.
Its contact $c$ is the valuation of the transverse coordinate
relative to that line, and the derivative bound is a lower bound
for the valuation of its first-order coefficient in the sense of
\cite[Lemma~4.1]{beal}. The short and long flags are the images
under $U\mapsto P_U$ of the roots of $U^3=1$ and $U^3=-1$,
respectively. The weight is the parameter of the test
\cite[(5.2)]{beal}.

First take targets on $B$. At a prime dividing $a$, let $m=v_q(B)$. Take
\[
 \gamma_q=.813+(m-6).146745
 \quad\text{or}\quad
 \gamma_q=.146745m-\eta_k
\]
respectively. Since $\operatorname{rad}(a)=\prod_{q\mid a}q\le a$, the target sum on $B$ is at least $\xi_k\log a$. The local verification is as follows.
\begin{itemize}
\item For $q>3$ and the first target, start at $m=6$. The short-flag contact, derivative bound and weight $(3,2,4/3)$ give $g_v>.813$ by~\cite[(5.2), Section 8, length twelve]{beal}. At the prime $3$ the contact and derivative bound are $3/2,1/2$ by Lemma 6.3 there, and the correction is $1/2$. The row for these data in (5.4) gives a corrected gain above $.799$, so the loss is below $7/78$. Each further unit of $m$ raises the two bounds by $1/2$, giving at least $.146745$ by Lemma 5.1 there.
\item For the second target and $q>3$, set $c=m/2$, and at $3$ set $c=m/2-3/2$ with correction $1/2$. In either case use the short flag with derivative bound $c-1$ and weight $c/2$. The estimate preceding~\cite[(8.1)]{beal} gives
\[
 g_v>.29349c+\frac{c\log(1-1/c)+1}{2.6}.
\]
The second term increases with $c>1$ and exceeds $-.045,-.034,-.031$ at $5,13/2,7$, respectively. Thus the loss is nonpositive also at $3$, since $1/2-(3/2).29349>.045$.
\item At $2\mid B$, Lemma 6.1 of~\cite{beal} gives corrected gain at least $.146745m-.09902+.3065$. The saving over either target exceeds $.2314$.
\end{itemize}
Here the incremental estimates start from the indicated lower bounds on the contact and its first-order coefficient, so they apply to odd $m$ as well as even $m$.

For (i) the target on $C$ is $h v_q(C)$. At $q>3$ with $m=v_q(C)\ge3$, Lemma 5.3 of~\cite{beal} covers this target. For $m\ge4$ the rate $4(.05112)+(m-4).107545/2$ saves at least $.0364$. At $m=1,2$ the zero-weight estimate in the proof of that lemma gives loss at most
\[
 mh+\tfrac5{13}(1-m/2)\le .235.
\]
At $m=2$ the bound is $.08404$, giving the stated deduction. For $q=3$ the loss is at most $7/78$ plus $.235$ if exceptional, by Lemma 6.4 there. At $2\mid C$ the loss is at most $-.30$ for $m\ge3$, and at most $\max\{h-1/26,2h-5/26\}<.235-.2314$ otherwise. At primes of $A$ all orders are at least six. With target zero Lemmas 5.3, 6.1 and 6.4 give loss zero or better above $3$, saving at least $4/13$ at $2$, and loss at most $7/78$ at $3$. At primes where all terms are units the same cited tests give loss at most zero above $3$ and $7/78$ at $3$. Since $c_*-.2314\log2<-.043$, summation proves~\eqref{eq:first}.

For (ii), at $q\mid C$ take target $4(.05112)+(v_q(C)-4).107545/2$. Its sum is at least $\beta_k\log b$ by $\operatorname{rad}(b)\le b$. Lemmas 5.3, 6.1 and 6.4 of~\cite{beal} give no loss above $3$, loss at most $7/78$ at $3$ and saving at least $.3097$ at $2$. The preceding bounds for $B$ or $A$ of order at least three already give saving greater than $3/13$ at $2$. It remains to check $m=v_q(A)=1,2$ with target zero. We give the details since these orders are absent from the stated estimate for $A$ in Lemma 5.3.

Write $\partial$ for the first-order coefficient with compatible representatives as in~\cite[Lemma 4.1]{beal}, and $\partial\log T=(\partial T)/T$ for $T\ne0$. At zero weight, if an integral chart has first-order coefficient of valuation at least $-\ell$, Lemma 5.2 there gives gain at least
\[
 -5\ell/13+
 \begin{cases}
 0&q>3,\\
 (4/13)\min(\ell,1/3)&q=3,\\
 (5/13)\min(\ell,1/2)&q=2 .
 \end{cases}
\]
For $q>3$, $1-r^2=A/C$ and $2r$ is a unit. Thus one of $U,1/U$ has valuation $m/3$ in a tame extension. Its first-order coefficient has valuation at least $m/3-1$, preserved in an integral chart since the transformation has unit determinant. The loss is at most $5(1-m/3)/13\le10/39$.

At $3$, one of $U,1/U$, say $U_0$, again has valuation $m/3$. Its cube lies in a tame extension. The logarithmic coefficient of this cube has valuation at least $-1$. Division by $3$ gives $v(\partial U_0)\ge m/3-2$. Equation (6.2) in~\cite{beal} gives chart bound $-\max(1/2,3/2-m/3)\ge-7/6$. Hence the loss is at most $5(7/6)/13-4/39=7/78+10/39$.

At $2$, $r^2=-B/C$ is a rational unit. The first-order rules give $v(\partial\log(r^2))\ge0$, hence $v(\partial r)\ge-1$. The valuations of $1-r,1+r$ sum to $m$ and their difference as elements has valuation one. They must both have valuation $m/2$ for $m=1,2$. Thus the height correction $\delta_v$ of~\cite[Lemma 3.2]{beal} equals $m/6$. In
\[
 U^3=\frac{(1+r)^2}{1-r^2}
\]
the logarithmic coefficient of the numerator has valuation at least $-m/2$ by $v(\partial(1+r))\ge-1$ and the factor $2$. The rational denominator gives at least $-1$. The compatible product rule, with integral errors, gives $v(\partial\log U)\ge-1$. Since $U$ is a unit, the integral chart with unit denominator retains this bound. Taking $\ell=1$ and including $m/6$ gives loss at most $5/26-m/6\le1/39=10/39-3/13$. This proves~\eqref{eq:second}.
\end{proof}

\section{Prime indices and the quantitative bound}\label{sec:prime}
At a prime index there is only one proper divisor of the index.
Consequently any prime factor of the difference that is not
primitive divides $a-y$. We first keep these factors in the
height estimate and remove them only after isolating the
cyclotomic quotient.

Put $b=|y|$ and $t=b/a$. Here $b$ is
the smaller base, distinct from the rate $b_k$ of Lemma~\ref{lem:rates}.
Set
\[
 E_n=\prod_{1\le v_q(N_n)\le2}q,\qquad
 D_n=n\sigma-\eta_n-.235\quad(n\ge13).
\]
\begin{proof}[Proof of Theorem~\ref{th:prod}]
For odd $n\ge13$ choose $(A,B,C)=(y^n,a^n,-N_n)$, with $BC<0$. For $L$ as in Lemma~\ref{lem:rates}(i), inequality~\eqref{eq:first} yields
\begin{equation}\label{eq:odd}
 D_n\log a+.0364\log L
 <.520+.235\log\frac{E_n}{a-y}.
\end{equation}
Indeed $y>0$ gives $M=a^n$ and $.235\log(1-t)-h\log(1-t^n)\le0$. The constant can then be replaced by $.347-.043=.304$. For $y<0$ we have $M=N_n$ and $|A|$ smallest. The constant is bounded by $.313-.043+(.235+r_0-h)\log2<.520$.

For an odd prime $p$ define
\[
 e_p=\mathbf1_{p\mid a-y},\qquad Q_p=F_p(a,y)/p^{e_p}.
\]
If a prime $q\mid N_p$ divides $a-y$, then $F_p\equiv p y^{p-1}\pmod q$. When $p\mid a-y$, expanding by the binomial theorem at $a=y+(a-y)$ gives $v_p(F_p)=1$. When $p\nmid a-y$, Fermat's theorem gives $p\nmid N_p$. Consequently $Q_p$ is supported exactly on the primitive primes, all congruent to $1\bmod p$, and their multiplicities agree with those in $N_p$. In particular $E_p\le(a-y)R_p$. Substitute $L=L_p$ and $E_p/(a-y)\le R_p$ in~\eqref{eq:odd}.
\end{proof}

\subsection{The finite check above thirteen}

\begin{proposition}[Prime indices above thirteen, computer-assisted]\label{r6:largeprime}
Under $\mathcal D$, every prime $p\ge17$ satisfies $R_p>1$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{r6:largeprime}]
Suppose $p\ge17$ and $R_p=1$. Theorem~\ref{th:prod} gives
\[
 D_p\log a+.0364\log L_p<.520 .
\]
We have $D_{47}\log2>.520$ and $D_{17}\log2+.0364\log250000>.520$. Thus $p\le43$ and $L_p<250000$. If $L_p=1$, $Q_p$ is a cube. Otherwise there exists a prime $q\equiv1\bmod p$ with $q^4\mid Q_p$, $q<250000$, and $D_p\log a+.0364\log q<.520$. One can stop testing $q$ when $q^4>p a^{p-1}$, since $Q_p\le p a^{p-1}$ by the geometric sum. To obtain the integer cutoffs in the table, extract powers of two
from the arguments of logarithms. On $1\le x\le2$ put $\tau=(x-1)/(x+1)$.
The sum $2\sum_{j=0}^{24}\tau^{2j+1}/(2j+1)$ underestimates $\log x$
by at most $2\tau^{51}/(51(1-\tau^2))$. This gives lower bounds for the
logarithms of the first excluded values. For every remaining coprime
pair we test the above divisibilities and compare $Q_p$ with the cube
of its integer cube root. The resulting counts are as follows.
\begin{center}\small
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
$p$ &17&19&23&29&31&37&41&43\\
\midrule
Largest $a$ tested&114&29&8&4&3&2&2&2\\
Coprime signed pairs&7966&538&42&10&6&2&2&2\\
Fourth-power or cube hits&0&0&0&0&0&0&0&0\\
\bottomrule
\end{tabular}
\end{center}
Here and below a fourth-power hit means divisibility by the fourth power of an eligible prime. This proves the prime assertion above thirteen.
\end{proof}

\section{Two comparisons at thirteen}\label{sec:13}
\begin{proposition}[The boundary prime, computer-assisted]\label{r6:thirteen}
Under $\mathcal D$, the primitive part $Q_{13}$ has a prime of multiplicity one or two.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{r6:thirteen}]
Assume $R_{13}=1$ and abbreviate $N=N_{13}$, $E=E_{13}$, $L=L_{13}$, $e=e_{13}$. We have $E\mid a-y$. Every primitive prime is at least $53$, the first prime congruent to $1\bmod13$.

\par\smallskip\noindent\textit{Using the size of the smaller base.}\quad
If $13\mid a-y$ to order one, then $v_{13}(N)=2$ and the refinement in~\eqref{eq:first} saves $.15096\log13$. At higher orders $13\nmid E$, so $E\le(a-y)/13$ and the same saving is available. Set
\[
 J=.0364\log L+.15096e\log13,\qquad w=.01827<D_{13}.
\]
Equation~\eqref{eq:odd} gives $w\log a+J<.520$, hence $L<2\,000\,000$. For the same ordering, $u\le t^{13}$ and $Z\le2$ in~\eqref{eq:arch} imply $Z^3\le4+6t^{26/3}$. Keeping the dependence on $t$ gives
\begin{align}
 w\log a+J &< W(t),\label{eq:W}\\
 W(t)&=\tfrac16\log(4+6t^{26/3})-.043+.235\log(1+t)
 +(r_0-h)\log(1+t^{13}).\notag
\end{align}
For positive $y$ we used the nonpositive logarithmic correction noted after~\eqref{eq:odd}.

\par\smallskip\noindent\textit{Reordering the same sum.}\quad
Take $A=N$, $B=a^{13}$, $C=-y^{13}$. A rational mark can occur only for $y<0$. It would give $U\in\mathbb Q(\zeta)$. For $q>3$ dividing $N$, the valuations of $1-r$ and $1+r$ are $0,v_q(N)$ in some order. Thus $v(U)=\pm v_q(N)/3$ is integral, since $q$ is unramified in $\mathbb Q(\zeta)$. It follows that $E\le6$. Returning to~\eqref{eq:first} for the original ordering with this bound gives
\[
 .25327\log a < .347-.043+.235\log6+(r_0-h)\log2<.812.
\]
Thus $a\le25$ in this exceptional case.

If all marks are nonrational, use~\eqref{eq:second} with $\alpha_{13}=1.873685$ and $\beta_{13}=.6884325$. We have $E\le2a$ and $M\le2a^{13}$, so
\begin{align*}
 \beta_{13}\log b
 &<(13r_0+10/39-\alpha_{13})\log a+
 .347+.118+(r_0+10/39-3/13)\log2\\
 &<\tfrac45\beta_{13}\log a+\beta_{13}\log(12/5).
\end{align*}
Consequently $t<(12/5)a^{-1/5}$, also true when $a\le25$. As $W$ increases, $a\ge350000$ would force $t<.19$ and
\[
 W(t)< W(.19)<.229<w\log350000.
\]
Hence $a\le350000$ and
$b<(12/5)\,350000^{4/5}<67000$. If $L>1$ or $e=1$, then $J\ge.0364\log53$. For $a\ge3000$ we would have $t<1/2$ and
\[
 W(t)<W(.5)<.284<w\log3000+.0364\log53.
\]
These contradictions to~\eqref{eq:W} give the two required search boxes. The same rational bounds on logarithms apply to both inequalities.
For the fractional power in $W(t)$ one may bound $.19^{26/3}$ by
$.19^8$ and $.5^{26/3}$ by $.00247$, as cubing verifies.

\par\smallskip\noindent\textit{Fourth powers and cubes.}\quad
When $L>1$, some prime $q\equiv1\bmod13$ below two million satisfies $q^4\mid Q_{13}$. Put $d=q^4$. Choose $g$ prime to $q$ with $g^{(q-1)/13}\not\equiv1\bmod q$ and put $\omega=g^{q^3(q-1)/13}\bmod d$. Euler's theorem and reduction modulo $q$ give order $13$. Such a $g$ exists since the multiplicative group modulo $q$ is
cyclic. Raising to $q^3$ preserves order thirteen modulo $q$, and
$\omega^{13}=1\bmod q^4$ by Euler's theorem. Each nonidentity
root lifts uniquely because the derivative $13T^{12}$ is a unit
there. The twelve powers $\omega^j$ for $1\le j\le12$ therefore
exhaust the possible residues of $y/a$ modulo $q^4$. For any such root $z$ we require $y=az-h'd$ with $0<|y|<a\le3000$. When $d>2\cdot3000^2$,
\[
 \left|\frac zd-\frac{h'}a\right|<\frac1d<\frac1{2a^2},
 \qquad \gcd(a,h')=1.
\]
Legendre's continued fraction criterion restricts $a$ to convergent
denominators~\cite[Theorem~184]{HW}. In fact $\gcd(a,h')=1$
because any common divisor would divide $y$. If $c_i$ are the
partial quotients of $z/d$, generate these denominators from
$d_{-2}=1,d_{-1}=0$ by $d_i=c_id_{i-1}+d_{i-2}$, stopping above
$3000$. For smaller $d$ every $a$ is tested. Since $d>6000$, the centered residue determines $y$. This gives $12\,385$ primes and $148\,620$ roots. Eight pairs survive, all for $q=53$,
\[
\begin{gathered}
 (383,104),\ (1441,-1350),\ (2638,533),\ (2777,-2430),\\
 (2963,-139),\ (1843,-538),\ (1292,-405),\ (1609,-711).
\end{gathered}
\]
There is no second eligible prime with fourth power dividing
$Q_{13}$, since it would have appeared in the same enumeration.
In the order displayed, the valuations at $53$ are $4$ in the first
seven cases and $5$ in the last. The residues of
$Q_{13}/53^{v_{53}(Q_{13})}$ modulo seven are
$2,2,2,2,2,2,2,4$. Under our supposition each remaining prime would
have multiplicity three. The quotient would therefore be a cube,
whereas the only cube residues modulo seven are $0,1,6$.

When $L=1$ the condition is $F_{13}=13^e z^3$. Use the following moduli
\[
 \begin{gathered}
 9,19,31,37,61,67,73,79,97,103,109,127,\\
 139,151,157,163,181,193,199,211,223,229,241,271.
 \end{gathered}
\]
For each such $d$, keep only the classes of $y$ for which $\gcd(a,y,d)=1$ and $F_{13}(a,y)$ belongs to $\{13^e s^3\bmod d\}$. This is a polynomial evaluation, using $13a^{12}$ at equal representatives. Intersect the resulting sets and impose the condition $a\equiv y\bmod13$ precisely when $e=1$, and require $0<|y|<a$. Test $e=1$ up to $a=3000$ and $e=0$ up to $a=350000$, $|y|\le67000$. The sieve is valid also when $a-y$ is not invertible modulo $d$,
since it uses the polynomial
$\sum_{i=0}^{12}a^{12-i}y^i$ before reduction. For each fixed $a$
start with all signed $y$ in the indicated interval, remove the
disallowed residue classes successively and finally test
$\gcd(a,y)=1$. The computer-assisted intersection gives no pair
for $e=1$ and the following four pairs for $e=0$.
\[
\begin{array}{r|r|r|r}
 a& y& F_{13}\bmod277 & F_{13}^{92}\bmod277\\\hline
112258&-47689&100&160\\
173089&55112&62&160\\
240759&-51566&207&160\\
291843&-66479&35&160
\end{array}
\]
Since $277$ is prime and $3\cdot92=276$, a nonzero cube modulo
$277$ has $92$nd power one. The last column rules out all four
cases. This proves $R_{13}>1$.
\end{proof}

\section{A small multiplicity at every length from twelve}\label{sec:all}
For a composite index we first seek a prime outside $a-y$.
An odd index permits passage to its largest prime divisor. At an
even index the factor $a^{n/2}+y^{n/2}$ separates all odd primes
of interest from the complementary difference. Neither reduction
by itself guarantees exact order $n$.

\begin{proof}[Proof of the first assertion of Theorem~\ref{th:main}]
Propositions~\ref{r6:largeprime} and~\ref{r6:thirteen} settle the primes.
It remains to consider the composite indices.
\par\smallskip\noindent\textit{Odd composite lengths.}\quad
Assume no prime $\ell\nmid a-y$ has multiplicity one or two in $N_n$. Then $E_n\mid a-y$. For odd composite $n\ge15$, \eqref{eq:odd} implies $D_n\log a<.520$, so $n\le46$. Let $p$ be the largest prime divisor of $n$. Any prime $q\mid Q_p$ has order $p$ and hence is larger than $p$. As $q\nmid n$, the geometric quotient $N_n/N_p$ is nonzero modulo $q$ by reduction at $a^p\equiv y^p$. Thus $v_q(N_n)=v_q(Q_p)$ and $Q_p$ must be cube-full.

\begin{center}\small
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
$n$&15&21&25&27&33&35&39&45\\
$p$&5&7&5&3&11&7&13&5\\
Largest $a$ tested&2812&13&6&4&3&2&2&2\\
Coprime signed pairs&$4\,808\,306$&114&22&10&6&2&2&2\\
Cube-full $Q_p$&0&0&0&1&0&0&0&0\\
\bottomrule
\end{tabular}
\end{center}
The single case is $(n,a,y)=(27,2,-1)$ with $Q_3=1$. Here $19\nmid a-y$ and $v_{19}(2^{27}+1)=1$, as is seen from $2^9+1=27\cdot19$ and $19\nmid3$. The enumeration of cube-full integers is described below.

\par\smallskip\noindent\textit{Even lengths.}\quad
Write $n=2k$, $k\ge6$, and put $S=a^k+y^k>0$. Every odd prime of $S$ is prime to $a-y$ and to $a^k-y^k$, by coprimality. It suffices to show that the odd part of $S$ is not cube-full. If it were, the product of primes of multiplicity one or two in $S$ would be at most two. Define
\[
 T_k=b_k+k(h-r_0)=.06512+(k-6)\sigma .
\]
We claim that
\begin{equation}\label{eq:k}
 T_k\log a<.520.
\end{equation}

If $y^k>0$, use $(A,B,C)=(y^k,-a^k,S)$. Here $BC<0$, $M=S$, and $|A|$ is smallest. Equation~\eqref{eq:first} with $\xi_k=b_k$ yields
\[
 T_k\log a<.313-.043+(.235+r_0-h)\log2<.520.
\]
For $y^k<0$ one has $k\ge7$ odd and $S=a^k-b^k$. If $b^k\le a^k/2$, apply~\eqref{eq:first} to $(b^k,a^k,-S)$ and use $S\ge a^k/2$ to obtain
\[
 T_k\log a<.347-.043+(.235+h)\log2<.520.
\]
For $b^k>a^k/2$, apply~\eqref{eq:second} to $(S,a^k,-b^k)$. Now $|A|$ is smallest and $\log b>\log a-(\log2)/k$. Hence
\[
 (b_k+\beta_k-kr_0)\log a
 <.313+.118+(1/39+\beta_k/k)\log2<.520 .
\]
Since $h<\beta_k/k<.054$, this proves~\eqref{eq:k} in every case. As $T_{38}\log2>.520$, only $6\le k\le37$ remain.

\par\smallskip\noindent\textit{The two finite ranges.}\quad
Every odd cube-full integer has the form $u^3v^4w^5$ with $u,v,w$ odd and positive. Indeed, every exponent $j\ge3$ belongs to $3\mathbb Z_{\ge1}$ or to $4+3\mathbb Z_{\ge0}$ or $5+3\mathbb Z_{\ge0}$. The converse is immediate. Enumerating the three factors under the bound $2^{56}$ and removing duplicates gives $546\,654$ integers, including $1$. The odd-length search fits this table since $Q_p\le p a^{p-1}$ and $Q_p$ is odd. The even-length search uses the following reductions.
\begin{itemize}
\item For $k=6$ test $a^4-a^2 y^2+y^4$. This is odd and divides $S$ with cofactor $a^2+y^2$. Their gcd divides $3$, by reducing the quartic modulo $a^2+y^2$. As $3\nmid a^2+y^2$, the two factors are coprime. The tested factor is at most $a^4$.
\item For $k=7$ test $Q_7(a,-y)$, which is odd, at most $7a^6$, and coprime to $a+y$. Its primes have the same multiplicities as in $S$.
\item For $8\le k\le37$ test the odd part of $S$ itself. For even $k$ the two signs coincide. The bound $2a^k\le2^{56}$ holds at every computed cutoff in this range.
\end{itemize}
Membership in the table is necessary in each case. The following enumeration leaves no admissible pair.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
$k$ & Largest $a$ in range & Pairs tested & Hits\\
\midrule
6&2937&$2\,622\,779$&0\\
7&388&$91\,630$&0\\
8&116&$4\,127$&0\\
9&52&$1\,658$&0\\
10--37&29&768&0\\
\bottomrule
\end{tabular}
\end{center}
This proves the first assertion of Theorem~\ref{th:main}. If $n$ is a power of two, the odd prime just obtained satisfies $(a/y)^{n/2}=-1$ modulo that prime, which forces order $n$.
\end{proof}

\section{Forcing exact order at mixed indices}\label{sec:mixed}
We now require the prime to be new at the full index. The price
of this stronger condition is the contribution from every proper
cyclotomic factor. We estimate their product before treating the
prime-power part of the index.

For an odd square-free $d>1$ let $\Phi_d(a,y)$ denote the homogeneous cyclotomic factor of $a^d-y^d$. Let $\omega(d)$ count the distinct prime factors of $d$. We first bound the product of all the proper factors.
\begin{lemma}\label{lem:mob}
For $s=\omega(d)\ge2$,
\[
 \frac{N_d}{\Phi_d(a,y)}
 \le a^{d-\varphi(d)+2^{s-2}}(1-(y/a)^d).
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:mob}]
Put $z=y/a$ and choose a prime $p\mid d$. For $P(x)=1+x+\cdots+x^{p-1}$, M\"obius inversion, with $\mu$ the M\"obius function, gives
\[
 \frac{\Phi_d(a,y)}{a^{\varphi(d)}}
 =\prod_{f\mid d/p}P(z^f)^{\mu(d/(pf))}.
\]
There are $2^{s-2}$ occurrences of each sign in the exponent. For $0<z<1$ we have $1\le P(z^f)\le1/(1-z)\le a$. For $-1<z<0$, both $f$ and $p$ are odd, so
\[
 \tfrac12\le\frac{1+|z|^{pf}}{1+|z|^f}\le1.
\]
Thus the displayed product is at least $a^{-2^{s-2}}$ for either sign. Multiplication by $N_d$ proves the claim.
\end{proof}

\begin{proposition}\label{prop:support}
Under $\mathcal D$, if $d>1$ is odd square-free with $\varphi(d)/d>10/11$, a primitive divisor at $d$ has multiplicity one or two.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:support}]
Every prime of $d$ is at least $13$. A prime index was already treated, so assume $s=\omega(d)\ge2$. If no primitive prime has multiplicity one or two, then $E_d\mid N_d/\Phi_d(a,y)$. Indeed every prime in $E_d$ divides $N_j$ for a proper divisor $j$ of $d$, and $N_j$ divides the product of all proper factors. Since $E_d$ is square-free, this suffices even if some of the factors intersect.

Use~\eqref{eq:first} for $(y^d,a^d,-N_d)$, retaining $E_d$ and dropping $L$. Define
\[
 B_d=d\sigma-.031-.235(d-\varphi(d)),\qquad
 \Delta_d=B_d-.235\,2^{s-2}.
\]
By Lemma~\ref{lem:mob}, with $z=y/a$, one obtains
\begin{equation}\label{eq:mixed}
 \Delta_d\log a <
 R_D-.043+(.235-h)\log(1-z^d)
 +r_0\log\max(1,1-z^d).
\end{equation}
For $y>0$ the right side is at most $.347-.043$. For $y<0$ it is bounded above by $.313-.043+(.235-h+r_0)\log2<.520$.

When $s\ge3$, the ratio condition gives
\[
 B_d>(\sigma-.235/11)d-.031>.00073d-.031 .
\]
As $d\ge13\cdot17\cdot19\cdot2^{s-3}$, it follows that $\Delta_d\log2>.520$. This is impossible.

When $s=2$ write $d=pq$, $p<q$. Now $pq>11(p+q-1)$. For $p=13,17,19$ the smallest possible $q$ are respectively $67,31,29$. For $p\ge23$ one has $q\ge29$. The expression
\[
 B_d=\sigma pq-.031-.235(p+q-1)
\]
increases in each prime for $p,q\ge13$. Evaluation at these four lower corners gives $B_d>.569$ and $d\ge500$. Thus $(.569-.235)\log a<.520$ forces $a\le4$. Now $|z|\le3/4$ and $u\le |z|^d$. In~\eqref{eq:arch} we have $Z^3\le4+6u^{2/3}<4+6\cdot10^{-4}$. Both correction logarithms in~\eqref{eq:mixed} are bounded above by $10^{-4}$. The right side is therefore less than $.190$, whereas $(.569-.235)\log2>.190$. This last contradiction proves the proposition.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:main}]
We may assume the odd part $m$ is greater than one. Let $d=\operatorname{rad}(m)$. Then $\varphi(d)/d=\varphi(m)/m$. For $n$ odd apply Proposition~\ref{prop:support} to $(a^{n/d},y^{n/d})$. If $r$ is the order of the original ratio at the resulting prime, $r/\gcd(r,n/d)=d$. For a prime $q\mid n$ let $b_q^*=v_q(n)$. The valuation on the left
is $\max(0,v_q(r)-b_q^*+1)$, and on the right it is one. Hence
$v_q(r)=b_q^*$. Primes outside $n$ have valuation zero in $r$ by
the same identity, proving $r=n$.

For $n$ even put $f=n/(2d)$ and use $(a^f,-y^f)$. The prime obtained is odd and $-(a/y)^f$ has odd order $d$, whence $(a/y)^f$ has order $2d$. Now $r/\gcd(r,f)=2d$ gives $r=n$ by the same argument. The prime divides $a^{n/2}+y^{n/2}$ but not $a^{n/2}-y^{n/2}$, so multiplication by the second factor preserves the multiplicity. This proves all assertions.
\end{proof}

\section{Consequences and boundaries}
A coefficient supported on earlier terms can absorb multiplicities
already present at smaller indices. The two conclusions of
Theorem~\ref{th:main} allow different supports for that coefficient.

\begin{corollary}\label{stmt:r6:9}
Subject to $\mathcal D$, for $n\ge12$ the equation $F_n(a,y)=c z^j$ with positive integers $c,z$ and $j\ge3$ has no solution if every prime of $c$ divides $a-y$. If the odd part $m$ satisfies $\varphi(m)/m>10/11$, the same conclusion holds when the primes of $c$ are allowed to divide any $N_s$ with $1\le s<n$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{stmt:r6:9}]
The small-multiplicity prime given by the respective part of Theorem~\ref{th:main} is absent from $c$. Its multiplicity on the right is a positive multiple of $j$, a contradiction.
\end{proof}

For primes $p\ge13$ we have $F_p=p^{e_p}Q_p$ with $p^{e_p}\mid a-y$.
Taking $c=p^{e_p}$ therefore excludes $Q_p=z^j$ even with $j=p$ and excludes products of distinct prime powers all of exponent at least three. For example $F_{13}(2,1)=8191$ and $F_{13}(2,-1)=2731$ are prime by trial division. The order of $2$ at the two primes is respectively thirteen and twenty-six.

The criterion allows arbitrarily many distinct prime factors in the index. Given $s\ge1$, take $s$ distinct primes larger than $11s$. Their product has totient ratio at least one minus the sum of their reciprocals, hence greater than $10/11$. This argument does not assert exact order at all composite indices. The threshold twelve for the first assertion is a sufficient threshold. We do not infer optimality or multiplicity one from these estimates.

\subsection{Growth of the squarefree product of the witnesses}
Theorem~\ref{th:prod} bounds the total logarithmic weight of the
witnesses. We give a uniform consequence at squarefree composite
indices without requiring information on $L_p$.
\begin{corollary}\label{stmt:r6:8}
Assume $\mathcal D$. For every prime $p\ge101$ one has
$R_p>a^{p/20}$. More generally, let $\mathcal P$ be a nonempty
finite set of such primes and put $N=\prod_{p\in\mathcal P}p$.
Then
\[
 \prod_{\substack{\ell\mid F_N(a,y)\\1\le v_\ell(F_N(a,y))\le2}}\ell
   >\frac{a^{\sum_{p\in\mathcal P}p/20}}{N}.
\]
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{stmt:r6:8}]
Since $\log a\ge\log2>.69$ and $p\ge101$,
\[
 \bigl(.146745+.04202-1/6-.235/20\bigr)p
    > .266+.520/.69.
\]
It suffices to substitute $101$ on the left. Dropping
$.0364\log L_p\ge0$ gives the first claim. Products $R_p$ for
distinct $p$ are coprime since the order of a fixed unit at a
given prime is unique. For $\ell\mid R_p$ the quotient
$(a^N-y^N)/(a^p-y^p)$ reduces to
$(N/p)y^{N-p}$ modulo $\ell$. If $\ell\nmid N$ this is a unit.
The original multiplicity is therefore preserved, and
$\ell\nmid a-y$ by the order condition. The product of all discarded
primes divides $N$ since the combined product is squarefree.
This gives the stated bound after passing to $F_N$.
\end{proof}

\section{Product estimates at arbitrary indices}\label{sec:wide}
The next bounds work directly with the full odd part, without
enumerating bases or testing the exceptional prime indices. For $n>2$
write $R_n$ for the product over exact order $n$ and multiplicity
one or two as in Theorem~\ref{th:prod}. Write $\omega(n)$ for the
number of distinct prime divisors of $n$.

\begin{lemma}\label{phiestimate}
For every $n>1$ we have
\[
 \big|\log\Phi_n(a,y)-\varphi(n)\log a\big|
       \le 2^{\omega(n)}\log a .
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{phiestimate}]
M\"obius inversion expresses the difference as
$\sum_{j\mid n}\mu(n/j)\log(1-(y/a)^j)$. Each argument lies between
$1/a$ and $2$, and exactly $2^{\omega(n)}$ coefficients are nonzero.
\end{proof}

\begin{theorem}[Two bounds at composite orders]\label{th:wide}
Assume $\mathcal D$. Write $n=2^i m$ with $m$ odd, $m\ge47$,
$f=n/m$ for $i=0$ and $f=n/(2m)$ otherwise. Set
\[
 A=a^f,\qquad Y=
 \begin{cases}y^f&i=0,\\-y^f&i\ge1,\end{cases}
 \qquad \vartheta=\log|y|/\log a,\qquad \tau=10/39 .
\]
Then
\begin{align*}
 \log R_n>&\log\Phi_m(A,Y)-m\log A\\
 &+\max\left\{
 \frac{(m\sigma-.031)\log A-.56}{.235}, \frac{(\alpha_m+\vartheta\beta_m-mr_0)\log A-.91}{\tau}
 \right\}.
\end{align*}
Consequently, for any fixed $\delta>0$, every sufficiently large
odd part $m$ satisfying
\[
 \frac{\varphi(m)}{m}\ge 1+\delta-
 \max\left\{\frac{\sigma}{.235},       \frac{.146745+.0537725\vartheta-r_0}{\tau}\right\}
\]
gives $R_n>a^{\delta\varphi(n)/2}$, uniformly in both bases and
the power of two. In particular the fixed ratio $0.906$ suffices
for existence, and $0.879$ suffices if $|y|\ge a^{.95}$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{th:wide}]
Let $N=A^m-Y^m$, and let $E$ be the product of its primes of
multiplicity one or two. As in the order calculation in Section~6,
an order $m$ prime of $A/Y$ has order $n$ for $a/y$ and retains its
valuation. Conversely order $n$ gives order $m$ for $A/Y$, using
the minus sign when $i\ge1$. Every other prime in $E$ divides a
proper factor, so
\[
            E\le R_n N/\Phi_m(A,Y).
\]
In~\eqref{eq:first} use the ordering $(Y^m,A^m,-N)$, take
$L=1$, and substitute this upper bound. We have
$\log N,H\le m\log A+\log2$ and $R_D-.043<.304$. Hence
\[
 .235(\log R_n-\log\Phi_m(A,Y)+m\log A)
 >(m\sigma-.031)\log A-.304-(.235-h+r_0)\log2.
\]
The total constant is below $.56$.

For the other ordering $(N,A^m,-Y^m)$ we must check the marks.
A rational mark would force $U\in\mathbb Q(\zeta)$, with
$\zeta$ the cube root used in Section~2. For each $q>3$ dividing
$N$ the two valuations of $1\pm r$ are $0,v_q(N)$ in some order.
Since $q$ is unramified in this quadratic field, $3\mid v_q(N)$,
and therefore $E\le6$. Applying~\eqref{eq:first} in the original
ordering with $N\ge A^{m-1}$ would give
\[
 (m\sigma-.031-h)\log A
       <.304+r_0\log2+.235\log6 .
\]
At $m=47$ this last inequality alone does not suffice. Instead use
$N\ge A^m$ since a rational mark requires $Y<0$. If $A\ge3$,
$(47\sigma-.031)\log3>.304+r_0\log2+.235\log6$.
For $A=2$ one has $Y=-1$, so $2^m+1$ is odd, $E\le3$ and
$H\le m\log2+2^{-m}$. Now
$(47\sigma-.031)\log2>.304+r_0 2^{-47}+.235\log3$,
again impossible. Thus~\eqref{eq:second} applies, and substitution
gives the other estimate since
\[
 .347+.118+(r_0+\tau-3/13)\log2<.91 .
\]
Finally $\beta_m=.0537725m-.01061$ and
$\varphi(n)=f\varphi(m)$. Apply Lemma~\ref{phiestimate} to
$(A,Y)$ and use $2^{\omega(m)}\le 2\sqrt m$ by the elementary
divisor bound. The error divided by $m\log A$ tends uniformly
to zero. The stated margin therefore leaves at least
$\delta m\log A/2\ge\delta\varphi(n)\log a/2$.
\end{proof}

For example $m=11^j$ has ratio $10/11$ and hence is outside the
strict condition in Theorem~\ref{th:main}. It works here for every
$j\ge3$ and arbitrary signed bases. Indeed $N/\Phi_m(A,Y)=A^{m/11}-Y^{m/11}$.
In the first comparison retain this exact expression. If $Y>0$,
the correction
$.235\log(1-(Y/A)^{m/11})-h\log(1-(Y/A)^m)$ is nonpositive.
If $Y<0$, the correction, including the change in $H$, is at
most $(.235+r_0-h)\log2$. Thus
$.235\log R_n>((\sigma-.235/11)m-.031)\log A-.56$,
positive already at $m=11^3$. This example uses neither the
finite tables of Sections~3--5 nor a comparison at exponent eleven.

\section{Simple primitive primes in short progressions}\label{sec:short}
We give a second argument that uses only rational $abc$ in its
ordinary asymptotic form. There is no dihedral input here.
Riasat~\cite{riasat} treats a fixed Lucas sequence on a density-one
set. For the defect method and simple primitive mass for Lehmer
pairs see also~\cite[\S5 and Appendix A]{StewartPM}.
The question here is uniformity on \emph{each} short progression,
including when the bases vary from one index to the next.

\begin{hypothesis}[Rational $abc$]\label{hyp:abc}
For each $0<\epsilon<1$ there is $C_\epsilon$ such that
$\log\operatorname{rad}(uvw)\ge (1-\epsilon)\log w-C_\epsilon$
for all coprime positive integers $u+v=w$.
\end{hypothesis}
This is the classical assertion in~\cite{OAIabc}. For the
verification record see~\cite{ABCcheck}. We state exactly the
input used and require no dependence of $C_\epsilon$ on $\epsilon$.

For $n>2$ put
\[
 P_n(a,y)=\prod_{\substack{\operatorname{ord}_\ell(a/y)=n\\
                         v_\ell(N_n)=1}}\ell,\qquad
 \rho(n)=n/\varphi(n).
\]
The next estimate makes the dependence on $\rho(n)$ explicit.
\begin{lemma}\label{deficit}
Under Hypothesis~\ref{hyp:abc},
\[
 \sup_{a,y}
 \frac{\left|\log P_n(a,y)-\varphi(n)\log a\right|}{n\log a}
       \longrightarrow0 .
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{deficit}]
The supremum is over the pairs in the introduction. Arrange
$N_n,y^n,a^n$ as a sum of positive integers by moving negative
terms across the equality. The largest is at least $a^n$, and
$\operatorname{rad}(a y)\le a^2$. Thus
\[
 0\le D=\log(N_n/\operatorname{rad}(N_n))
     \le(\epsilon n+2)\log a+C_\epsilon+\log2 .
\]
Each prime with valuation $b\ge2$ contributes $b\log\ell$
to $\log N_n$ and $(b-1)\log\ell$ to $D$. The former is at most
twice the latter. Every prime of valuation one in $N_n$ that divides
$\Phi_n(a,y)$ has exact order $n$, since smaller order would put it in
another factor of the same product. Conversely an order $n$ prime
occurs only in $\Phi_n(a,y)$. Therefore
\[
 0\le\log\Phi_n(a,y)-\log P_n(a,y)\le2D .
\]
Use Lemma~\ref{phiestimate}, $2^{\omega(n)}\le2\sqrt n$ and
$\log a\ge\log2$, and let first $n$ grow and then $\epsilon$ tend to zero.
\end{proof}

\begin{theorem}[Uniform short progressions]\label{th:short}
Assume Hypothesis~\ref{hyp:abc}. Fix $c>0$ and put
$L(x)=\log\log\log x$ for sufficiently large $x$. Let $\mathcal I$
be any progression of $H\ge cL(x)$ integers in $(x/2,x]$, with
positive step $b$ coprime to its first term. Then for every $\epsilon>0$
all but $o(H)$ indices $n\in\mathcal I$ satisfy simultaneously
for every allowed pair
\[
      \left|\frac{\log P_n(a,y)}{\varphi(n)\log a}-1\right|
        \le\epsilon .
\]
For any choices $(a_n,y_n)$, possibly different at each index,
\[
  \sum_{n\in\mathcal I}\frac{\log P_n(a_n,y_n)}{n\log a_n}
     =\sum_{n\in\mathcal I}\frac{\varphi(n)}{n}+o(H)\gg_c H .
\]
If $H/L(x)\to\infty$, the sum equals
$H\prod_{p\nmid b}(1-p^{-2})+o(H)$, with $p$ ranging over primes.
All errors are uniform in the progression and the pairs.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{th:short}]
Set $Z=(\log x)^2$. Each prime $p\le Z$ divides at most
$H/p+1$ terms, with none when $p\mid b$. Each term has at most
$\log x/\log Z$ distinct prime factors above $Z$. Since
$-\log(1-1/p)\le2/p$, this gives
\begin{align*}
 \sum_{n\in\mathcal I}\log\rho(n)
 &\le 2H\sum_p p^{-2}
       +2\sum_{p\le Z} p^{-1}+\frac{2H\log x}{Z\log Z}
 \ll H+L(x).
\end{align*}
Here we used Mertens' estimate $\sum_{p\le Z}1/p=\log\log Z+O(1)$.
Thus the mean is bounded by a constant depending only on $c$.
The mean of $1/\rho(n)$ is bounded below by a positive constant
by the arithmetic--geometric mean inequality. The proportion with
$\rho(n)>T>1$ is $O_c(1/\log T)$. For the rest multiply
Lemma~\ref{deficit} by $\rho(n)\le T$. First fix $T$, take
$x\to\infty$, then let $T$ tend to infinity. This proves the
simultaneous conclusion. Direct summation of Lemma~\ref{deficit}
gives the assertion with an additive $o(H)$.

To evaluate the mean when $L(x)=o(H)$, first retain only primes
$p\le B$ in $\varphi(n)/n=\prod_{p\mid n}(1-1/p)$, with $B$ fixed.
Expanding this finite product and counting terms divisible by each
squarefree divisor yields
$H\prod_{p\le B,\,p\nmid b}(1-p^{-2})+O(2^{\pi(B)})$.
Indeed moduli meeting $b$ divide no term, and the others give
one residue class each. The discarded factors change the sum by
at most
\[
 H\sum_{p>B}p^{-2}+\sum_{p\le Z}p^{-1}
       +\frac{H\log x}{Z\log Z}.
\]
Divide by $H$ and take the limits in the order $x\to\infty$,
$B\to\infty$. This also controls the tail of the Euler product.
\end{proof}

\begin{corollary}[Dilations]\label{dilations}
Let $G$ be the gcd of the first term and the positive step $b$
of the progression, and fix $C\ge1$. Under the same $abc$
hypothesis, assume $\rho(G)\le C$, $x/G\to\infty$ and
$H\ge cL(x/G)$. The simultaneous and additive conclusions of
Theorem~\ref{th:short} still hold, with implied constants now
allowed to depend on $C$. If $H/L(x/G)\to\infty$, the weighted
sum in that theorem is
\[
        H\frac{\varphi(G)}{G}\prod_{p\nmid b}(1-p^{-2})+o(H).
\]
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{dilations}]
Dividing the progression by $G$ gives a coprime progression in
$(x/(2G),x/G]$. For $n=Gj$ the inequality
$\log\rho(n)\le\log C+\log\rho(j)$ transfers the bounded mean.
Apply Lemma~\ref{deficit} at the original $n$, so there is
no change to either base and the order sought is still $n$.
For the final formula use
\[
 \frac{\varphi(Gj)}{Gj}=\frac{\varphi(G)}G
                \prod_{p\mid j,\,p\nmid G}(1-p^{-1}).
\]
Apply the finite-product argument above at scale $x/G$, omitting
primes dividing $G$ from the outset. The remaining contributing
primes also avoid $b/G$, hence avoid $b$. Omitting factors cannot
increase the bound on the discarded tail.
\end{proof}
For example, one may dilate a short interval by an arbitrarily
large power of two with no increase in the length requirement.
If $x/G$ instead remains bounded as $x\to\infty$, then
$\rho(n)$ is uniformly bounded and Lemma~\ref{deficit} gives
the relative estimate at every index.

\begin{remark}[A limitation of the mean argument]
For each $H\ge1$ take disjoint finite sets of primes
$\mathcal P_1,\ldots,\mathcal P_H$, each with
$\sum_{p\in\mathcal P_i}1/p\ge H$, possible by divergence.
The Chinese remainder theorem permits arbitrarily large $x$ with
$p\mid x-H+i$ for every $p\in\mathcal P_i$. Choose $x$ with
$L(x)\ge H^2$. On this whole interval $\log\rho(n)\ge H$.
Thus on unrestricted shorter intervals a uniform positive lower
bound for the mean of $\varphi(n)/n$ fails. This is a limitation
on the argument, not a counterexample to existence of a simple prime.
\end{remark}

\section{Quantitative estimates at prescribed orders}\label{sec:moving}
Two explicit inputs lead to different conclusions. We record
the parameter dependence since, for instance, the tower of height
six in \cite[Theorem~A]{OAIabc} suffices for the qualitative rational
hypothesis but does not give the rate used directly below.

\subsection{Neighbouring rational orders}
Let $T_0(b)=b$ and $T_{i+1}(b)=2^{T_i(b)}$. The rational input
$\mathsf A_{\mathbb Q}$ of Alp\"oge, an anonymous collaborator and
Claude~\cite{AACq} states that, for every integer $u\ge0$ and primitive
positive sum $a+b=c$,
\[
 c\le T_3(12u+90)\operatorname{rad}(abc)^{1+1/(u+1)} .
\]
We use this as an explicit hypothesis. Sutherland's source
and verification report are in~\cite{AACq}.

\begin{proposition}\label{adjacent}
Assume $\mathsf A_{\mathbb Q}$. Let $n_1,\ldots,n_J$ be distinct
integers in $(x/2,x]$. Suppose
$\rho(\gcd(n_i,n_j))\le B$ for every $i\ne j$.
After removing at most one index, all the remaining indices $n$
satisfy, simultaneously for every allowed pair,
\[
 \left|\frac{\log P_n(a,y)}{\varphi(n)\log a}-1\right|
      \ll \sqrt{\frac{B}{\log\log x}} .
\]
In particular this applies to two consecutive indices with $B=1$.
For fixed $\epsilon>0$, distinct indices in $(x/2,x]$ at which
the relative error can exceed $\epsilon$ have distance at least
$\exp((\log x)^{c_\epsilon})$ with some $c_\epsilon>0$, for large $x$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{adjacent}]
Take $u=\lfloor(\log\log n)/(24\log2)\rfloor$. Then
$\log T_3(12u+90)\le(\log2)2^{2^{90}\sqrt{\log n}}=n^{o(1)}$.
The proof of Lemma~\ref{deficit}, with exponent loss $1/(u+2)$
and additive error at most $\log T_3(12u+90)$, bounds the
relative error by $O(\rho(n)/\log\log x)$. Mertens' estimate
gives $\rho(v)\ll\log\log(3v)$ for $v\ge1$. Indeed the
product for primes $\le\log(3v)$ has this bound, and the remaining
prime factors contribute a bounded factor since there are at most
$\log v/\log 2$ of them. Thus
\[
 \rho(n_i)\rho(n_j)
 =\rho(\gcd(n_i,n_j))\rho(\operatorname{lcm}(n_i,n_j))
 \ll B\log\log x .
\]
Discard the largest $\rho(n_i)$. For the last claim two such
errors force $\rho(\gcd(n_i,n_j))\gg_\epsilon\log\log x$.
Use the same upper bound on the gcd, which divides the difference,
then decrease the positive exponent constant to absorb a factor of three.
\end{proof}

\subsection{Simultaneous growth of degree and prescribed branch}
For a number field $F$, write $f=[F:\mathbb Q]$,
$\Delta_F=\log|\operatorname{disc}(F)|/f$. Use the absolute logarithmic
Weil height $h$, with all complex embeddings counted individually.
Write $v_{\mathfrak q}$ for additive prime ideal valuations with
value group $\mathbb Z$, and $N\mathfrak q$ for the absolute norm.
Prime sums in $F$ assign weight $\log N\mathfrak q/f$ to
$\mathfrak q$. For $x\in F\setminus\{0,1\}$ put
\[
 R_F(x)=\frac1f
 \sum_{v_{\mathfrak q}(x)\ne0\ \text{or}\ v_{\mathfrak q}(1-x)>0}
                          \log N\mathfrak q .
\]
Replacing the last $>0$ by $\ne0$ gives the same support.

\begin{hypothesis}[$\mathsf A_{\rm fields}$]\label{Afields}
For every $F,x$ as above and integer $u\ge0$,
\begin{equation}\label{eq:AA}
 h(x)\le (1+1/(u+1))R_F(x)
 +T_2(2^{16}(u+2))
     \left(\Delta_F+(1+\log f)^{2^{2^{13}(u+2)}}\right).
\end{equation}
\end{hypothesis}
This is the third conjunct of the field statement
of Alp\"oge, an anonymous collaborator and Claude~\cite{AACf},
with the usual absolute height normalization. In the source the
identifier ends in \texttt{BoundedDegree.InequalityFixedDegree},
but its quantifier over $F$ is unrestricted. We keep this
input separate from the fixed-degree moving-form comparison
of~\cite[Theorem~B]{OAIabc}. We do not claim a formalization
of the applications here.

Fix an algebraic number $\gamma\ne0$ of infinite multiplicative
order. Let $K=\mathbb Q(\gamma)$, $d=[K:\mathbb Q]$ and $h=h(\gamma)$.
For $m\mid n$ and any primitive $m$th root $\xi$, set $E=K(\xi)$.
Define $S_{n,m}(\gamma,\xi)$ to be the total weight in $E$ of
the prime ideals $\mathfrak p$ satisfying
\begin{equation}\label{branchprime}
 v_{\mathfrak p}(\gamma)=0,\quad
 \operatorname{ord}_{\mathfrak p}(\gamma)=n,\quad
 v_{\mathfrak p}(\gamma^n-1)=1,\quad
 \gamma^{n/m}\equiv\xi\pmod{\mathfrak p}.
\end{equation}
At $m=1$ write $S_{n,1}(\gamma)$.
For $\gamma=a/y$ this is $\log P_n(a,y)$.
At general $m$ the condition at $\xi$ specifies one branch of the
cyclotomic factorization in the field containing the prescribed root.

\begin{theorem}[Simple primes on each branch]\label{th:moving}
Assume Hypothesis~\ref{Afields}. For each fixed $0<\alpha<1$,
uniformly as $n\to\infty$ over all $\gamma,m,\xi$ satisfying
\[
                  dm\le n\exp(- (\log n)^\alpha),
\]
one has
\[
 S_{n,m}(\gamma,\xi)
 =\frac{\varphi(n)}{\varphi(m)}h
    \left(1+O_\alpha\left(\frac{1}{\log\log n}\right)\right).
\]
In particular every sufficiently large $n$ works simultaneously
for all rational bases, independently of its totient ratio.
\end{theorem}

For comparison, \cite[Appendix~E, Theorem~E.1]{StewartPM} gives
the qualitative simple-ideal estimate in bounded degree for $m=1$
under a varying-field inequality. We use the twist principle of
that paper but count contacts directly on each branch. A truncated
inclusion--exclusion avoids summing an archimedean error over all
divisors when $nh$ can be smaller than the divisor count. We need
no lower bound for a complex absolute value of $\Phi_n(\gamma)$.

\begin{proof}[Proof of Theorem~\ref{th:moving}]
Write $L=\log\log n$ and $U=(\log n)^\alpha$.
We may assume $n$ sufficiently large in terms of $\alpha$.

\smallskip\noindent\emph{Field and height costs.}
We use
\begin{equation}\label{fieldcost}
 h\gg 1/(d\log^3(2d)),\qquad
 \Delta_{K(\zeta_r)}\le 2(d-1)h+\log d+\log r
\end{equation}
for every primitive $r$th root $\zeta_r$. The first bound follows
from Dobrowolski's theorem~\cite{Dob}, with bounded degrees covered
by finiteness of bounded-height points there. For the second,
the absolute discriminant of $K$ is at most the absolute polynomial
discriminant of the primitive integral minimal polynomial
$A\prod_{i=1}^d(T-\gamma_i)$ with $A>0$.
Indeed, if its coefficients are $A,a_1,\ldots,a_d$, use the
integral lattice basis $1,B_1,\ldots,B_{d-1}$ where
$B_j=A\gamma^j+a_1\gamma^{j-1}+\cdots+a_{j-1}\gamma$.
At finite places with $|\gamma|>1$ integrality follows by rewriting
$B_j=-a_j-\cdots-a_d\gamma^{j-d}$. Its discriminant is the
polynomial discriminant by the triangular change of basis.
Hadamard's inequality applied to the Vandermonde determinant
bounds it by $d^d\big(A\prod_i\max(1,|\gamma_i|)\big)^{2d-2}$.
The expression in parentheses equals $e^{dh}$ by the product
formula and multiplicativity of the local polynomial maximum
norm at finite places. For $F=K(\zeta_r)$, the relative different
divides the derivative of the minimal polynomial of $\zeta_r$
over $K$ evaluated there, hence divides $r\zeta_r^{r-1}$ by
factorization of $T^r-1$. To see the first divisibility, the
trace-dual of $\mathcal O_F$ is contained in the trace-dual of
$\mathcal O_K[\zeta_r]$, the latter being the power-basis lattice
divided by that derivative, by Lagrange interpolation. Inverting
gives the claim. The discriminant tower formula proves~\eqref{fieldcost}.

\smallskip\noindent\emph{Enlarging the prescribed order.}
Put $Y=U/32$ and
\[
 r=m\prod_{\substack{p\mid n,\ p\le Y\\ p\nmid m}}p,
 \qquad k=n/r,\qquad F=K(\zeta_r).
\]
Here $p$ runs over rational primes.
Then $r\mid n$, and $\log(r/m)\le4Y$ by the elementary Chebyshev
bound. In particular $dr\le n e^{-7U/8}$ and $k/d\ge e^{7U/8}$.
In $F$ choose any primitive $r$th root $\zeta$.
Let $\mathcal P$ consist of the primes $p\mid k$ with $p\nmid r$.
All such primes exceed $Y$, and
\begin{equation}\label{tailproduct}
 \sum_{p\in\mathcal P}1/p\ll_\alpha1,\qquad
 \prod_{p\in\mathcal P}(1-1/p)=
       \frac{\varphi(n)}{k\varphi(r)}\gg_\alpha1 .
\end{equation}
Indeed up to $\log n$ use Mertens' reciprocal prime estimate
at $Y$ and $\log n$. Beyond $\log n$ at most $\log n/L$ primes
divide $n$.

\smallskip\noindent\emph{Simple contacts.}
For a squarefree divisor $l$ of $\prod_{p\in\mathcal P}p$
let $\zeta_l'$ be the unique $r$th root with $(\zeta_l')^l=\zeta$,
and put $x_l=\gamma^{k/l}/\zeta_l'$. Let $C_l$ be the weight
in $F$ of prime ideals $\mathfrak q$ outside $n$ with
$v_{\mathfrak q}(1-x_l)=1$. Set $H_l=kh/l$. We claim
\begin{align}
 C_l&\le H_l+\log2\qquad\text{for all }l,\label{cup}\\
 C_l&=H_l(1+O_\alpha(1/L))
                   \qquad(\log l\le U/4).\label{clow}
\end{align}
Indeed the positive valuations of $1-x_l$, counted with
multiplicity, have total weight at most $h(1-x_l)\le H_l+\log2$.
The weight counted once is at least $R_F(x_l)-2h$, since the
support of $x_l$ costs at most $h(\gamma)+h(1/\gamma)$.
Each valuation $b\ge2$ pays $2-b\le0$ when subtracting the total
with multiplicity from twice the total counted once. Discarding
primes over $n$ costs at most $\log n$ in distinct weight.
Thus $C_l\ge2R_F(x_l)-4h-H_l-\log2-\log n$.

In~\eqref{eq:AA} take $u=\lfloor\alpha L/(2^{18}\log2)\rfloor$.
Since $f\le dr\le n$,
\[
 \log T_2(2^{16}(u+2))=O(U^{1/4}),\quad
 2^{2^{13}(u+2)}\log(1+\log f)=O(U^{1/32}\log(2L)).
\]
Consequently the additive term there is bounded by
$e^{o(U)}(1+dh+\log n)$ by~\eqref{fieldcost}. For the stated
$l$ we have $H_l\ge e^{5U/8}dh$ and $1/(dh)\ll\log^3(2n)$.
All these additive errors, as well as $4h+\log2+\log n$, are
$o(H_l/L)$. This proves~\eqref{clow} uniformly.

\smallskip\noindent\emph{Extracting exact order.}
Inside the set counted by $C_1$, let the condition at $p\in\mathcal P$
be that $\gamma^{n/p}\equiv1\bmod\mathfrak q$.
For each $l$ the intersection of the conditions at $p\mid l$
is exactly the set counted by $C_l$. In fact the conditions
jointly mean $\gamma^{n/l}\equiv1$, so $\gamma^{k/l}$
reduces to an $r$th root whose $l$th power is $\zeta$.
The roots remain distinct outside $n$. Conversely the contact
at $x_l$ gives all the stated congruences. The valuation is
unchanged on raising to the $l$th or $r$th power at a contact,
since these exponents are units. Hence the simplicity conditions
match. A contact in $C_1$ already forces the order of $\gamma^k$
to be $r$, so the order of $\gamma$ contains the full $p$-part
of $n$ for each $p\mid r$. Removing the union of the conditions
for $p\in\mathcal P$ leaves precisely~\eqref{branchprime}
for $r,\zeta$. Primes over $n$ could never have order $n$.

First treat $p\le Z=\exp(\sqrt U)$ in this union.
Use the two Bonferroni bounds cut at $J=\lfloor L\rfloor$ and
$J+1$. Each contributing $l$ satisfies
$\log l\le(J+1)\sqrt U\le U/4$. The summed errors in~\eqref{clow}
are $O_\alpha(kh/L)$ by
$\prod_{p\in\mathcal P}(1+1/p)\ll_\alpha1$.
The two corresponding main sums for the complement differ from
the product over $p\le Z$ by at most
\[
 kh\sum_{j\ge J}\frac{(\sum_{p\in\mathcal P}1/p)^j}{j!}
       =o_\alpha(kh/L).
\]
For the primes above $Z$, the union costs at most
$O(kh\log n/Z+\log n)$ by~\eqref{cup}, also $o(kh/L)$.
Their effect on the product is $O(\log n/Z)$.
We conclude that
\[
 S_{n,r}(\gamma,\zeta)=kh\prod_{p\in\mathcal P}(1-1/p)
                +O_\alpha(kh/L)
 =\frac{\varphi(n)}{\varphi(r)}h(1+O_\alpha(1/L)).
\]

\smallskip\noindent\emph{Returning to $m$.}
The extension $F/E$ is unramified outside $n$ by the same
derivative argument as before. Each prime ideal of $E$ of
order $n$ therefore has primes above it whose normalized
weights sum to its own weight, with multiplicities unchanged.
Each such prime of $F$ selects just one primitive $r$th root by
reduction of $\gamma^k$. It contributes over the prescribed
branch precisely when that root raised to $r/m$ equals $\xi$.
There are $\varphi(r)/\varphi(m)$ such lifts by surjectivity
of the reduction of unit groups modulo $r$ to those modulo $m$.
Summing the last estimate gives the theorem.
\end{proof}

\begin{corollary}[A large norm in each branch]\label{cor:largenorm}
Assume Hypothesis~\ref{Afields}. For fixed $0<\delta<1$ and
$dm\le n^{1-\delta}$, at least one prime ideal in~\eqref{branchprime}
satisfies
\[
 N\mathfrak p\ \ge\
 \left(\frac{\delta}{2(1+\delta)}-o_\delta(1)\right)
                 \frac{\varphi(n)^2 h}{\varphi(m)} .
\]
For rational bases and $m=1$ the prime itself is at least
$(1/4-o(1))\varphi(n)^2\log a$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:largenorm}]
Write $M=\varphi(n)h/\varphi(m)$, so
$M\ge n^{\delta-o(1)}$ by~\eqref{fieldcost} and Mertens' bound.
Take $X=b\varphi(n)M$ for a fixed
$0<b<\delta/(2(1+\delta))$. Every norm in question is a prime
power congruent to $1$ modulo $n$. Above any given rational
prime $p$, the total normalized weight is at most $\log p$,
since the sum of the residue degrees is at most $[E:\mathbb Q]$.
Consequently norms $p\le X$ of residue degree one contribute,
by the Montgomery--Vaughan Brun--Titchmarsh bound~\cite{MV},
\[
 \frac{2X\log X}{\varphi(n)\log(X/n)}
 \le \big(2b(1+\delta^{-1})+o_\delta(1)\big)M
\]
as an upper bound. Here $b$ is held fixed while $n$ grows.

For fixed $j\ge2$, the congruence $p^j\equiv1\bmod n$
has at most $2j^{\omega(n)}=n^{o_j(1)}$ unit classes by the
structure of the unit groups modulo prime powers. Indeed they
are cyclic at odd powers of primes, and at a power of two at
most one additional factor of order two occurs. Also
$\omega(n)=o(\log n)$ since $\omega(n)!\le n$.
Thus powers of this degree contribute at most
\[
 n^{o_j(1)}(1+X^{1/2}/n)\log X=o_\delta(M)
\]
for fixed $j$, using $X\le n M$, $M\ge n^{\delta-o(1)}$.
For all $j\ge J>2+2/\delta$ together the underlying primes
are at most $X^{1/J}$, of total log weight
$O(X^{1/J})=o_\delta(M)$. These estimates also hold when
$h$ grows without an upper bound, since $\log X=O_\delta(\log M)$.
Theorem~\ref{th:moving} gives total weight $(1+o(1))M$,
so a norm must exceed $X$. Let $b$ tend to the stated constant.
For rational bases with $m=1$, take $\delta$ arbitrarily close to one.
\end{proof}
The norm bound for general degree need not bound the underlying
rational prime by the same quantity. The conclusion at $m=1$ is
a weighted statement about prime ideals even when the extension is
not normal.

\section{Conclusions}
A common dihedral estimate gives control of prime multiplicities for two variable bases, including opposite signs. When the odd part of the index has sufficiently large totient ratio, bounding the contribution of the proper cyclotomic factors forces the ratio of the bases to have the prescribed multiplicative order. At index thirteen the second ordering is essential to the stated finite search. The second comparison improves the range for large comparable bases.
The independent short-progression argument gives near-full simple
mass for most orders in every indicated progression. Its qualitative rational input alone leaves
orders of very small totient ratio untreated. The distinct
field bound in Hypothesis~\ref{Afields} gives all sufficiently
large orders and permits prescribed cyclotomic branches.

\section{Code and reproducibility}
The computational supplement~\cite{data} is identified by Zenodo DOI
\href{https://doi.org/10.5281/zenodo.25250981}{10.5281/zenodo.25250981}.
Paths in this section are relative to \path{III/}. From the
archive root run \texttt{bash run.sh --check III} with Python
assertions enabled.

The product and short-progression arguments in
Sections~\ref{sec:wide}--\ref{sec:moving} require no executable
verification. They have the distinct inputs stated there.

\path{reproduce.py} runs four independent programs and compares
their output with the complete reference files.
\path{prime_indices.py} checks the eight prime indices from 17
through 43. At 13, \path{bounds13.py} verifies the two search
regions and \path{verify13.py} constructs the lifts modulo fourth
powers, tests the cube conditions and rejects the four final pairs
modulo 277. Finally \path{extend.py} tests the odd composite and
even ranges and the constants of the mixed-index argument. The
checks use rational arithmetic for the bounds. They begin with
the inequalities obtained under $\mathcal D$.

\section*{Use of artificial intelligence}
ChatGPT and Codex were used to locate references, explore and review
arguments, check finite calculations and edit the exposition.


\begin{thebibliography}{99}

\bibitem{bhv} Y. Bilu, G. Hanrot and P. M. Voutier, with an appendix by M. Mignotte,
\emph{Existence of primitive divisors of Lucas and Lehmer numbers},
J. Reine Angew. Math. \textbf{539} (2001), 75--122.

\bibitem{riasat} S. Riasat, \emph{On primitive divisor multiplicities of Lucas sequences},
preprint, 2026, \href{https://arxiv.org/abs/2611.20650}{arXiv:2611.20650}.

\bibitem{mih} P. Mih\u ailescu, \emph{The strong Fermat--Catalan equation},
preprint, 2025, \href{https://arxiv.org/abs/2509.18275}{arXiv:2509.18275}.

\bibitem{beal} OpenAI, \emph{Beal's conjecture and primes of order three},
\href{https://github.com/openai/math/blob/main/preprints/Beals-conjecture-and-primes-of-order-three-December-14-2026/paper.pdf}{OpenAI Math Release preprint}, 14 December 2026.

\bibitem{spectral} OpenAI, \emph{Absolute spectral height inequalities on the projective line},
\href{https://github.com/openai/math/tree/main/preprints/Absolute-spectral-height-inequalities-on-the-projective-line-December-14-2026}{OpenAI Math Release preprint}, 14 December 2026.

\bibitem{lean} OpenAI, \href{https://github.com/openai/math/blob/main/lean/docs/385.md}{\emph{Lean documentation for the Beal and Fermat theorems}}, Scope, December 2026.

\bibitem{StewartPM} S. Pineda Montoya, \emph{Large primitive prime factors of cyclotomic values and Stewart's 1977 conjecture}, 2026, \href{https://hexagonmath.org/2612.02055v1}{Hexagon 2612.02055v1}.

\bibitem{HW} G. H. Hardy and E. M. Wright,
\emph{An Introduction to the Theory of Numbers}, sixth edition,
revised by D. R. Heath-Brown and J. H. Silverman, Oxford University Press, 2008.

\bibitem{OAIabc} OpenAI, \href{https://github.com/openai/math/tree/main/preprints/The-abc-conjecture-December-11-2026}{\emph{The $abc$ conjecture}}, preprint, 11 December 2026.

\bibitem{ABCcheck} A. Sutherland, \href{https://math.mit.edu/~drew/abc/}{\emph{The $abc$ conjecture. Verification status}}, MIT, 15 December 2026, ClassicalABC and EffectiveABC.

\bibitem{AACq} L. Alp\"oge, an anonymous collaborator and Claude,
\emph{Rational $abc$ inequality}, 2026.
\href{https://math.mit.edu/~drew/alpoge-anon-claude/project-11/logs/AbcInequalityRationals.lean}{Statement, lines 26--38}
and A. Sutherland's \href{https://math.mit.edu/~drew/alpoge-anon-claude/project-11/index.html}{project 11 verification report}.

\bibitem{AACf} L. Alp\"oge, an anonymous collaborator and Claude,
\emph{Number-field $abc$ inequalities}, 2026.
\href{https://math.mit.edu/~drew/alpoge-anon-claude/project-13/logs/AbcInequalityFields.lean}{Statement, lines 71--79}
and A. Sutherland's \href{https://math.mit.edu/~drew/alpoge-anon-claude/project-13/index.html}{project 13 verification report}.

\bibitem{Dob} E. Dobrowolski, On a question of Lehmer and the number
of irreducible factors of a polynomial,
\href{https://doi.org/10.4064/aa-34-4-391-401}{\emph{Acta Arith.} \textbf{34} (1979), 391--401}.

\bibitem{MV} H. L. Montgomery and R. C. Vaughan, The large sieve,
\href{https://doi.org/10.1112/S0025579300004708}{\emph{Mathematika} \textbf{20} (1973), 119--134}.

\bibitem{data} S. Pineda Montoya, \emph{Implications of Beal's conjecture and related Diophantine problems.
Computational supplement}, version 1.0.0, Zenodo (2026).
\href{https://doi.org/10.5281/zenodo.25250981}{doi:10.5281/zenodo.25250981}.

\end{thebibliography}
\end{document}